\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\kol}{\mathcal{K}}
\newcommand{\bark}[1]{\overline{#1}}
\newcommand{\lang}{\mathcal{L}}
\DeclareMathOperator{\suc}{succ}

\title[The Kolakoski sequence is morphic iff it has a parity lock]{The Kolakoski sequence is morphic\\
if and only if it has a parity lock}
\author{Johnny Paglino}
\thanks{Independent. ORCID: \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}
\date{December 2026}

\begin{document}

\begin{abstract}
The Kolakoski sequence $1,2,2,1,1,2,1,2,2,1,\dots$ is the sequence over $\{1,2\}$ that
begins with $1$ and equals its own sequence of run lengths. It is an open problem whether
it is morphic, that is, a letter-to-letter image of an infinite word generated by iterating
a substitution. We say that the sequence has a parity lock if every sufficiently long
factor occurs only at places of one parity. We prove that the Kolakoski sequence is
morphic if and only if it has a parity lock. No recurrence hypothesis is needed. We do not
decide which case holds. A separate computer-assisted result says that any parity lock has
length at least $22{,}701{,}074$; the equivalence does not depend on it.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Definitions and result}
The Kolakoski sequence
\[
  \kol=k_1k_2k_3\ldots=1,2,2,1,1,2,1,2,2,1,\ldots
\]
is the sequence over $\{1,2\}$ that begins with $1$ and equals its own sequence of run
lengths. That is, the runs of $\kol$ alternate between the letters $1$ and $2$, starting
with $1$, and run number $i$ has length $k_i$. A \emph{factor} of $\kol$ is a finite word
$k_i k_{i+1}\ldots k_{i+n-1}$; we say that it \emph{occurs at} the position $i$.

\begin{definition}
Let $h\ge1$. The sequence $\kol$ has a \emph{parity lock of length $h$} if no word of
length $h$ occurs in $\kol$ both at an odd and at an even position. It has a \emph{parity
lock} if it has one of some length $h$.
\end{definition}

A word inherits the lock of its prefixes, so a parity lock of length $h$ is also one of every
larger length. Thus $\kol$ has no parity lock if and only if for every $n$ some
word of length $n$ occurs in $\kol$ at positions of both parities.

A \emph{substitution} $\sigma$ on a finite alphabet $\Sigma$ maps each letter to a finite
word, and is extended to words by concatenation. It is \emph{prolongable} on the letter
$a$ if $\sigma(a)$ begins with $a$ and $|\sigma^n(a)|\to\infty$; then the words
$\sigma^n(a)$ converge to an infinite word $\sigma^\omega(a)$. An infinite word is
\emph{morphic} if it is $\tau(\sigma^\omega(a))$ for such a $\sigma$ and a \emph{coding} $\tau$,
that is, a map from letters to letters. The substitution need not be primitive. It may
map letters to the empty word, but this gives nothing new: by a theorem of Cobham
\cite[Theorem~2]{CLR}, every morphic word can be written as $\tau(\sigma^\omega(a))$
with a coding $\tau$ and a \emph{nonerasing} $\sigma$, one for which no $\sigma(b)$ is
empty.

\begin{theorem}\label{thm:main}
The Kolakoski sequence is morphic if and only if it has a parity lock.
\end{theorem}

Whether $\kol$ is morphic is an open problem, and it stays open here.

\subsection{History and earlier work}
The sequence appears in a paper of Oldenburger~\cite{Oldenburger} of 1939 and became known
through a problem posed by Kolakoski~\cite{Kolakoski} in 1965. Dekking and Keane~\cite{DK} work with
the sequence $\kappa=k_2k_3k_4\ldots=2,2,1,1,2,\dots$ without the first letter. They recall that $\kappa$ is not purely morphic, that
is, not itself of the form $\sigma^\omega(a)$ (Dekking~\cite{Dekking}), and state that it is open whether $\kappa$ is morphic.
For the second question the first letter does not matter: by Cobham's theorem \cite[Theorem~2]{CLR}, adding or removing one letter at the beginning of
a word does not change whether it is morphic. (Replace the first letter of the generating word by a new one, and let the output of the new letter
contain the added letter, or be empty.)

The closest earlier result is due to Cassaigne and Henry~\cite[Theorem~1.40]{CH}. A finite
word over $\{1,2\}$ is \emph{smooth} if one can repeatedly take its run lengths, leaving out a run of length one at either end, and always
stays over $\{1,2\}$ until the word is empty \cite[Definitions~1.11 and~1.13]{CH}. Every factor of
$\kol$ is smooth, and it is conjectured that every smooth word is a factor of $\kol$. They
prove two implications, stated here for $\kol$ in place of $\kappa$.
\begin{itemize}
\item If every smooth word is a factor of $\kol$, then $\kol$ is not morphic.
\item If some smooth word is not a factor of $\kol$, and $\kol$ is uniformly recurrent, then $\kol$
  is morphic, and it is linearly recurrent.
\end{itemize}
The change from $\kappa$ to $\kol$ is harmless. Every smooth word can be extended to the left, so if all smooth words
occur in $\kol$, they all occur in $\kappa$. And if $\kol$ is uniformly recurrent, then so is $\kappa$, with the same factors.
In the proof of the second statement they first obtain a parity lock, with the help of uniform
recurrence, and then build a substitution on the factors of a fixed length. That
construction proves one half of Theorem~\ref{thm:main}: a parity lock makes $\kol$
morphic. They do not state this implication separately. We give the construction in
Section~\ref{sec:easy}, without any recurrence. The other half,
that a morphic $\kol$ has a parity lock, is to our knowledge new, and so is the
equivalence. Our search of the literature was not exhaustive.

The proof of the other half uses facts on the minimal components of substitution
subshifts, which are known in greater generality. For nonerasing substitutions,
Berth\'e, Steiner, Thuswaldner and Yassawi~\cite[Proposition~5.15]{BSTY} proved that the points of the subshift
have only finitely many different languages. B\'eal, Perrin and
Restivo~\cite[Proposition~10.8]{BPR} proved in general that a subshift generated by a
substitution contains only finitely many subshifts, and Henry~\cite[Theorem~1.23,
Corollary~1.29]{Henry} described and counted the minimal ones. Minimal substitution
subshifts are linearly repetitive; see Damanik and Lenz~\cite{DL}, Shimomura~\cite[Corollary~3.35]{Shimomura}
and, in general, \cite[Theorem~10.6]{BPR}. We need only a special
case, and we give a direct proof of it (Proposition~\ref{prop:morphic}), so that the paper is
self-contained apart from Cobham's theorem.

The parities of iterated run positions of $\kol$ were studied by Della Corte~\cite{DellaCorte},
under the name \emph{history of parity}, for the lengths of iterated expansions of factors and prefixes. Cassaigne, Espinoza, Rigo and
Stipulanti~\cite[Proposition~14]{CERS} show that the Thue--Morse word in base $3/2$ has the
opposite of a parity lock: each of its factors occurs at positions of both parities. Dekking and
Keane~\cite{DK} proved that this word is not morphic.

\subsection{Two letters of the same parity}
Consider the analogous sequences over $\{a,b\}$, where $a\ne b$ have the same parity. They always have a
parity lock. Indeed, if $a$ and $b$ are odd, the starting position of a run has the parity of
its index, up to a constant, and the index of the run determines its letter; if $a$ and
$b$ are even, all runs start at positions of the same parity. So a word that shows the beginning of a run
determines the parity of its position. These sequences are known to be morphic (Sing; see~\cite[Proposition~1.25]{CH2}). Over
$\{1,2\}$ we know of no such simple reason for a lock.

\subsection{What the theorem does not give}
The theorem does not decide whether $\kol$ is morphic. If $\kol$ has no lock of length $h$,
a finite computation can show this, by finding a word of length $h$ at both parities. But no
finite computation of this kind excludes locks of all lengths, and we do not know how to
prove a lock from finitely many terms. The theorem gives no bound on the length of a lock in
terms of the size of a substitution. It says nothing about the frequency of the letters.

\subsection{Idea of the proof}
\emph{A lock makes $\kol$ morphic.} The word $k_ik_{i+1}\ldots$ gives the lengths of the runs
$i,i+1,\dots$ of $\kol$, and the parity of $i$ gives their letters. If there is a lock, a window of length
$h$ at $i$ knows the parity of $i$. So it determines the next piece of $\kol$ one level down, including
the windows that start in run $i$. This is a substitution on windows.

\emph{Without a lock $\kol$ is not morphic.} Without a lock, arbitrarily long words
$w$ occur at both parities. Read as run lengths, they give a long factor of $\kol$ whose
complement (exchange $1$ and $2$) is a factor too. So the closed set $X$ of two-sided words
generated by $\kol$ contains minimal subsystems that come with their complements. In a
minimal subsystem we count the left-infinite pasts that can be followed by both letters. If a
subsystem is its own complement, then it has at least twice as many of these pasts as the
subsystem of its run lengths. If $\kol$ were morphic, there would be only finitely many
minimal subsystems, each with a finite number of such pasts, and taking run lengths would permute
the subsystems. Going once around a cycle would show that a finite positive number
is at least twice itself.

\section{A parity lock makes the sequence morphic}\label{sec:easy}

For $n\ge0$ let $P(n)=k_1+\dots+k_n$. Run $i$ of $\kol$ occupies the positions
$P(i-1)+1,\dots,P(i)$. It has length $k_i$, and its letter is $1$ if $i$ is odd and $2$ if
$i$ is even.

\begin{proposition}\label{prop:easy}
If $\kol$ has a parity lock, then $\kol$ is morphic.
\end{proposition}

\begin{proof}
Let $h$ be the length of a lock. For $i\ge1$ let $b_i=k_ik_{i+1}\ldots k_{i+h-1}$ be the window of
length $h$ at $i$. There are only finitely many different windows.

\emph{The window $b_i$ determines $k_i$ and the windows at all positions of run $i$.} It
determines the parity of $i$ by the lock, so it determines both the lengths and the letters of the
runs $i,i+1,\dots,i+h-1$. Hence it determines the word
\[
  e=k_{P(i-1)+1}\ldots k_{P(i+h-1)} .
\]
The last $h-1$ of these runs have at least one letter each, so $|e|\ge k_i+h-1$. Therefore
the $k_i$ windows $b_{P(i-1)+1},\dots,b_{P(i)}$ lie inside $e$, at its first $k_i$ places, and
they are determined by $b_i$.

\emph{The substitution.} Take as alphabet the windows $b_i$ with $i\ge2$, and define
\[
  \sigma(b_i)=b_{P(i-1)+1}\ldots b_{P(i)} ,
\]
a word of $k_i$ letters. This is well defined by the first step; note that $P(i-1)+1\ge2$ for
$i\ge2$. Since $P(1)=1$ and $P(2)=3$, we have $\sigma(b_2)=b_2b_3$, and
\begin{equation}\label{eq:fixed}
  \sigma(b_2)\sigma(b_3)\sigma(b_4)\ldots=b_2b_3b_4\ldots .
\end{equation}

\emph{The first letter.} The sequence \eqref{eq:fixed} codes $k_2k_3\ldots$. To include $k_1$
we add two new letters $c_1,c_2$ and put
\[
  s(c_1)=c_1c_2,\qquad s(c_2)=b_3,\qquad s(b)=\sigma(b)\ \text{ for the windows } b .
\]
Let $x=c_1c_2b_3b_4b_5\ldots$. Removing the first two letters $b_2b_3$ from both sides of
\eqref{eq:fixed} gives $\sigma(b_3)\sigma(b_4)\ldots=b_4b_5\ldots$. Hence
\[
  s(x)=c_1c_2\,b_3\,\sigma(b_3)\sigma(b_4)\ldots=c_1c_2b_3b_4b_5\ldots=x .
\]
The substitution $s$ is nonerasing and $s(c_1)$ begins with $c_1$. The word $s^{n+1}(c_1)$ is
$s^n(c_1)$ followed by the nonempty word $s^n(c_2)$. So $s$ is prolongable on $c_1$, and
$s^\omega(c_1)=x$, because each $s^n(c_1)$ is a prefix of $s^n(x)=x$. The coding $c_1\mapsto1$,
$c_2\mapsto2$, $b\mapsto$ (first letter of $b$) maps $x$ to $k_1k_2k_3\ldots=\kol$.
\end{proof}

\section{The two-sided hull and its minimal subsystems}\label{sec:hull}

\subsection{Notation}
For a letter $q\in\{1,2\}$ let $\bark q=3-q$, and for a word $w$ over $\{1,2\}$, finite or
infinite, let $\bark w$ be its \emph{complement}, with every letter $q$ replaced by $\bark q$.

Let $S$ be the shift on bi-infinite words, $(Sx)_n=x_{n+1}$. A \emph{subsystem} is a nonempty closed
set $Y$ of bi-infinite words over a finite alphabet with $SY=Y$. It is \emph{minimal} if it has no
smaller subsystem inside. Every subsystem contains a minimal one, and in a minimal subsystem every
orbit $\{S^nx:n\in\Z\}$ is dense. Two minimal subsystems are equal or disjoint. We write
$\lang(Y)$ for the set of finite factors of the words of $Y$.
We use the same words for a homeomorphism $T$ of a compact set in place of $S$.

Let $X$ be the set of all bi-infinite words whose finite factors are all factors of $\kol$. This
is a subsystem; it is nonempty by compactness. We call it the \emph{hull} of $\kol$. By a
\emph{minimal subsystem of $X$} we mean one contained in $X$.

\subsection{Derivation}
The runs of $\kol$ have length at most $2$, so this holds for the words of $X$ too. Let
$B=\{x\in X:x_{-1}\ne x_0\}$ be the set of words in which a run begins at the index $0$. It is open
and closed in $X$, and for every $x\in X$ one of $x,Sx$ lies in $B$. For $x\in B$ number the runs of
$x$ so that run $0$ begins at the index $0$, and let $Dx=y$, where $y_j$ is the length of run $j$.
Let $Tx=S^{y_0}x$, the shift to the beginning of the next run. Then $T$ is a
homeomorphism of $B$, $D$ is continuous, and
\begin{equation}\label{eq:DT}
  D(Tx)=S(Dx),\qquad D\bark x=Dx\ \text{ whenever } \bark x\in X .
\end{equation}
Conversely, given $y=Dx$ and the letter $x_0$, one can write down $x$.

\begin{lemma}\label{lem:onto}
$D$ maps $B$ onto $X$.
\end{lemma}

\begin{proof}
\emph{$D(B)\subseteq X$.} Let $x\in B$ and let $i\le j$. The runs $i,\dots,j$ of $x$, together with the
letters before and after them, form a factor of $\kol$. In $\kol$ these are complete
runs as well, so their lengths are consecutive letters of $\kol$. Hence every
factor of $Dx$ is a factor of $\kol$.

\emph{$D(B)\supseteq X$.} Let $y\in X$. For each $N$ the word $y_{-N}\ldots y_N$ occurs in $\kol$,
say as $k_{i-N}\ldots k_{i+N}$ with $i=i(N)$. So the runs $i-N,\dots,i+N$ of $\kol$ have these lengths. Let
$q$ be a letter such that run $i(N)$ has letter $q$ for infinitely many $N$. Let $x$ be the
bi-infinite word with run lengths $y$ in which run $0$ begins at the index $0$ and has letter $q$.
Every factor of $x$ is a factor of $\kol$, so $x\in B$, and $Dx=y$.
\end{proof}

\begin{lemma}\label{lem:minimal}
\textup{(i)} If $A$ is a minimal subsystem of $X$, then $DA:=D(A\cap B)$ is a minimal subsystem of $X$.

\textup{(ii)} Every minimal subsystem $Y$ of $X$ is $DA$ for some minimal subsystem $A$ of $X$.

\textup{(iii)} $X$ contains no periodic word.
\end{lemma}

\begin{proof}
(i) The set $A\cap B$ is nonempty, compact and invariant under $T$ and $T^{-1}$. Let $x\in A\cap B$. The
$S$-orbit of $x$ is dense in $A$, and $B$ is open, so the points of this orbit that lie in $B$ are
dense in $A\cap B$. These points are the $T$-orbit of $x$. So every $T$-orbit in
$A\cap B$ is dense. By \eqref{eq:DT}, $D(A\cap B)$ is a compact set, invariant under $S$ and $S^{-1}$, in which
every $S$-orbit is dense. It is contained in $X$ by Lemma~\ref{lem:onto}.

(ii) The set $D^{-1}(Y)\subseteq B$ is nonempty by Lemma~\ref{lem:onto}, compact, and
invariant under $T$ and $T^{-1}$ by \eqref{eq:DT}. Let $M$ be a minimal $T$-invariant closed subset. Put
$A=M\cup SM$. Since $T$ moves by one or two places, $A=\bigcup_{n\in\Z}S^nM$, so $A$ is a subsystem of $X$, and $A\cap B=M$. Every $S$-orbit
in $A$ meets $M$ and contains a $T$-orbit in $M$, which is dense in $M$. So every $S$-orbit in $A$ is dense in
$A$, and $A$ is minimal. Finally $DA=D(M)$ is a subsystem contained in $Y$, so it equals $Y$.

(iii) Suppose that $X$ contains periodic words, and let $x$ be one with the smallest
possible period $p$. It is not constant. After a shift we may assume $x\in B$. Let $r$ be the
number of runs that begin at the indices $0,\dots,p-1$. Then $Dx\in X$ has period $r\le p$. By the choice of
$p$ we have $r=p$, so all runs of $x$ have length $1$ and $Dx$ is the constant word
$\ldots111\ldots$. But $111$ is not a factor of $\kol$.
\end{proof}

Part (iii) also follows from the stronger theorem of Carpi~\cite{Carpi} and
Lepist\"o~\cite{Lepisto} that $\kappa$ contains no cube, that is, no factor $uuu$ with $u$ nonempty. (Every factor of a word of $X$ occurs in
$\kappa$.)

\begin{lemma}\label{lem:selfcomp}
Suppose that $\kol$ has no parity lock and that $X$ has only finitely many minimal subsystems.
Then $D$ permutes the minimal subsystems of $X$, and $\bark A=A$ for at least one of them.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:minimal}, $A\mapsto DA$ is a map from the finite set of minimal subsystems onto
itself. So it is a permutation.

For every $n$ there is a word $w$ of length $n$ that occurs in $\kol$ at an even position $i$
and at an odd position $j$. Then the runs $i,\dots,i+n-1$ and the runs $j,\dots,j+n-1$ of $\kol$ have the same
lengths and opposite letters. So they form two words $u$ and $\bark u$, both of
length at least $n$, and both are factors of $\kol$. Center such pairs at the index $0$ and take a limit for $n\to\infty$. This gives a bi-infinite word $x$ such that both $x$
and $\bark x$ lie in $X$. Hence the set
$X\cap\bark X=\{x\in X:\bark x\in X\}$ is a subsystem. Let $A$ be a minimal subsystem in
it. Then $\bark A$ is a minimal subsystem of $X$ too, and $D\bark A=DA$ by \eqref{eq:DT}. As
$D$ is injective on minimal subsystems, $\bark A=A$.
\end{proof}

\section{Branching pasts}\label{sec:past}

Let $Y$ be a subsystem over $\{1,2\}$. A left-infinite word $u=\ldots u_{-2}u_{-1}$ is a
\emph{branching past} of $Y$ if there are $y,y'\in Y$ with $y_n=y'_n=u_n$ for all $n<0$ and
$y_0=1$, $y'_0=2$. Let $R(Y)$ be the set of branching pasts of $Y$.

\begin{lemma}\label{lem:nonempty}
If $A$ is a minimal subsystem of $X$, then $R(A)\ne\emptyset$.
\end{lemma}

\begin{proof}
Suppose first that for every $n$ there is a word $w$ of length $n$ with $w1,w2\in\lang(A)$. A limit of such words, aligned at their right ends, gives a
left-infinite word all of whose suffixes $w$ satisfy $w1,w2\in\lang(A)$. By compactness it
is a branching past of $A$.

Otherwise there is an $n$ such that each word of length $n$ in $\lang(A)$ has only one
possible next letter. Let $x\in A$. Among the words $x_i\ldots x_{i+n-1}$, $i\ge0$, two are equal, say
those at $i$ and at $i+p$ with $p\ge1$. Since each window determines the next one, $x_{m+p}=x_m$ for all $m\ge i$. A limit
of $S^{m}x$ for $m\to\infty$ is a periodic word in $A$, which contradicts
Lemma~\ref{lem:minimal}(iii).
\end{proof}

\begin{lemma}\label{lem:lift}
Let $A$ be a minimal subsystem of $X$. Then $|R(A)|\ge|R(DA)|$. If $\bark A=A$, then
$|R(A)|\ge2\,|R(DA)|$.
\end{lemma}

\begin{proof}
\emph{The lifts.} For a left-infinite word $u$ over $\{1,2\}$ and a letter $q$ let $F_q(u)$ be the left-infinite
word that consists of complete runs with the lengths $\ldots,u_{-2},u_{-1}$ and alternating letters,
the last of these runs having letter $\bark q$, followed by one more letter $q$. The pair $(q,u)$ can be
recovered from $F_q(u)$: the last letter is $q$, and after its removal the run lengths, read from
the right, are $u_{-1},u_{-2},\dots$. So different pairs $(q,u)$ have different lifts $F_q(u)$.

\emph{A criterion.} Let $u\in R(DA)$, with $y,y'\in DA$ as in the definition. Suppose that there
are $x,x'\in A\cap B$ with $Dx=y$, $Dx'=y'$ and $x_0=x'_0=q$. Then $F_q(u)\in R(A)$. Indeed,
$\ldots x_{-1}x_0$ and $\ldots x'_{-1}x'_0$ are both equal to $F_q(u)$. Run $0$ of $x$ has length $1$, so
$x_1=\bark q$. Run $0$ of $x'$ has length $2$, so $x'_1=q$.

\emph{The case $\bark A=A$.} Let $u\in R(DA)$. Choose $x,x'\in A\cap B$ with $Dx=y$ and $Dx'=y'$.
For each $q\in\{1,2\}$ we may replace $x$ by $\bark x$, and $x'$ by $\bark{x'}$, if necessary, so that
$x_0=x_0'=q$. So $F_1(u)$ and $F_2(u)$ both lie in $R(A)$. As the lifts of different pairs are
different, $|R(A)|\ge2|R(DA)|$.

\emph{The case $\bark A\ne A$.} Then $A\cap\bark A=\emptyset$, since both are minimal. If
$x,z\in A\cap B$ and $Dx=Dz$, then $z=x$ or $z=\bark x$, and the second is impossible. So $D$ is a
continuous bijection from the compact set $A\cap B$ onto $DA$, and hence a homeomorphism. So there is a continuous function
$g:DA\to\{1,2\}$ with $g(Dx)=x_0$ for $x\in A\cap B$. There is an $N$ such that $g(y)$ depends only on
$y_{-N},\dots,y_N$. By \eqref{eq:DT} and since runs alternate, $g(Sy)=\bark{g(y)}$.

Let $u\in R(DA)$ with $y,y'$ as in the definition. The words $S^{-N-1}y$ and $S^{-N-1}y'$ agree at all indices $n\le N$. So
$g(S^{-N-1}y)=g(S^{-N-1}y')$, and after $N+1$ shifts $g(y)=g(y')$. Call this letter
$q$. The words $x,x'\in A\cap B$ with $Dx=y$, $Dx'=y'$ then have $x_0=x'_0=q$, and
$F_q(u)\in R(A)$. So each $u\in R(DA)$ has at least one lift in $R(A)$, and
$|R(A)|\ge|R(DA)|$.
\end{proof}

For a subsystem $Y$ let $p_Y(n)$ be the number of words of length $n$ in $\lang(Y)$.

\begin{lemma}\label{lem:linear}
Let $Y$ be a subsystem over $\{1,2\}$ and suppose that $p_Y(n)\le Cn$ for all $n\ge1$. Then
$|R(Y)|\le C$.
\end{lemma}

\begin{proof}
Let $u^{(1)},\dots,u^{(m)}$ be different elements of $R(Y)$. For all $n\ge n_0$ their
suffixes of length $n$ are different. Each of these suffixes has both continuations in $\lang(Y)$, and
every word of $\lang(Y)$ has at least one. So $p_Y(n+1)-p_Y(n)\ge m$ for $n\ge n_0$, and
$p_Y(n)\ge m(n-n_0)$. Hence $m\le C$.
\end{proof}

\section{Morphic words without periodic words in the hull}\label{sec:morphic}

The hull of an infinite word $w$ is the set of bi-infinite words whose finite factors are all
factors of $w$.

\begin{proposition}\label{prop:morphic}
Let $w$ be a morphic word whose hull contains no periodic word. Then the hull has only finitely
many minimal subsystems, and for each of them, $A$ say, there is a constant $C$ with
$p_A(n)\le Cn$ for all $n\ge1$.
\end{proposition}

The assumption on periodic words is used only in Lemma~\ref{lem:gap} below. The proof takes up the rest of this section.

\subsection{Setting}
By Cobham's theorem \cite[Theorem~2]{CLR}, $w=\tau(z)$ with $z=\sigma^\omega(a)$, a nonerasing
substitution $\sigma$ on a finite alphabet $\Sigma$, and a coding $\tau$. We may remove from $\Sigma$ the
letters that do not occur in $z$. We have $\sigma(z)=z$. Every factor of $z$ occurs in $\sigma^m(a)$ for
all large $m$, and all $\sigma^m(b)$, $b\in\Sigma$, are factors of $z$.

For each $b\in\Sigma$ the length $|\sigma^m(b)|$ does not decrease with $m$. Call $b$
\emph{bounded} if these lengths are bounded, and \emph{growing} otherwise. The image of a bounded letter
consists of bounded letters. The image of a growing letter contains a growing letter. The letter $a$ is
growing. Let $C_0$ be a common bound for the lengths $|\sigma^m(b)|$ over all $m$ and all
bounded $b$.

\subsection{Bounded gaps}
\begin{lemma}\label{lem:gap}
There is a constant $G$ such that every factor of $z$ that consists of bounded letters has length at most
$G$.
\end{lemma}

\begin{proof}
\emph{Prefixes.} For a growing letter $c$ let $\beta_m(c)$ be the longest prefix of $\sigma^m(c)$ that
consists of bounded letters. Write $\sigma(c)=v_c\,f(c)\ldots$, where $v_c$ consists of bounded letters and $f(c)$ is
the first growing letter. Then $\beta_m(c)=\sigma^{m-1}(v_c)\,\beta_{m-1}(f(c))$, and therefore
\[
  \beta_m(c)=V_0V_1\ldots V_{m-1},\qquad V_j=\sigma^{m-1-j}\bigl(v_{f^j(c)}\bigr).
\]
The lengths $|V_j|$ are bounded, by a constant that depends neither on $m$ nor on $c$. The sequence $f^j(c)$ is
eventually periodic in $j$. For each of the finitely many words $v=v_b$ the words
$\sigma^i(v)$ have bounded length, so they take finitely many values, and $\sigma^i(v)$ is eventually
periodic in $i$. So there are $P\ge1$ and $J\ge0$, independent of $m$ and $c$, with
\[
  V_{j+P}=V_j\qquad\text{whenever } j\ge J\text{ and } m-1-j-P\ge J .
\]
Hence $\beta_m(c)$ is, up to a bounded number of blocks at each end, a power of the word
$W=V_J\ldots V_{J+P-1}$. The length of $W$ is bounded, so only finitely many words $W$ occur. If the
lengths $|\beta_m(c)|$ were unbounded, there would be one nonempty word $W$ all of whose powers are factors of
$z$. Then all powers of $\tau(W)$ would be factors of $w$, and the hull of $w$ would contain
a periodic word. This is excluded. So $|\beta_m(c)|\le H$ for a constant $H$.

\emph{Suffixes.} In the same way, the longest suffix $\gamma_m(c)$ of $\sigma^m(c)$ that consists of bounded
letters has length at most $H$, if $H$ is chosen large enough.

\emph{Gaps.} Let $G=2H+C_0\max_b|\sigma(b)|$. We show by induction on $m$ that in $\sigma^m(c)$, $c$
growing, there are at most $G$ letters between two consecutive growing letters. This is trivial for $m=0$. For
$m\ge1$ write $\sigma(c)=v_0c_1v_1c_2\ldots c_rv_r$ with growing letters $c_i$ and words $v_i$ of bounded letters. Then
$\sigma^m(c)=\sigma^{m-1}(v_0)\sigma^{m-1}(c_1)\ldots\sigma^{m-1}(v_r)$. A gap either lies inside some $\sigma^{m-1}(c_i)$, or
it is $\gamma_{m-1}(c_i)\,\sigma^{m-1}(v_i)\,\beta_{m-1}(c_{i+1})$. In both cases its length is at most $G$.

Every factor of $z$ occurs in some $\sigma^m(a)$, and the bounded letters before the first and after the last
growing letter of $\sigma^m(a)$ number at most $H$ each. This proves the lemma.
\end{proof}

\subsection{Reduction to the source}
Let $Z$ be the hull of $z$, and let $Z_w$ be the hull of $w$. The coding $\tau$ maps $Z$ onto $Z_w$: each central
block of a word $x\in Z_w$ is $\tau$ of a factor of $z$, and a limit of these factors is a
preimage of $x$. Let $A$ be a minimal subsystem of $Z_w$. The set $\{x\in Z:\tau(x)\in A\}$ is a subsystem, so it contains a
minimal subsystem $W$, and $\tau(W)=A$ because $A$ is minimal. Thus different $A$ have different $W$,
and $p_A(n)\le p_W(n)$. So it is enough to prove the two claims of
Proposition~\ref{prop:morphic} for the minimal subsystems $W$ of $Z$.

\subsection{Finitely many minimal subsystems}
For growing letters write $c\to c'$ if $c'$ occurs in $\sigma(c)$. If $\sigma$ is replaced by $\sigma^N$, $N\ge1$, the word $z$, the bounded letters,
and the constants $C_0$ and $G$ can be kept, and the relation $\to$ is replaced by its $N$-th power. Some power of
a relation on a finite set is idempotent. So we may assume that $\to$ is idempotent:
\[
  c\to c'\quad\Longleftrightarrow\quad c'\text{ occurs in }\sigma^m(c)\qquad\text{for every } m\ge1 .
\]
In particular $\to$ is transitive. Let $\suc(c)=\{c':c\to c'\}$; this set is never empty.

Let $W$ be a minimal subsystem of $Z$. Fix $m$. Since $z=\sigma^m(z)$, the word $z$ is a concatenation of
tiles $\sigma^m(b)$, $b\in\Sigma$. A long enough factor of $z$ contains more than $G$ consecutive complete tiles. By
Lemma~\ref{lem:gap} one of them is $\sigma^m(c)$ with $c$ growing. So for each $m$ there is a growing $c$
with $\sigma^m(c)\in\lang(W)$. Choose a $c$ that works for infinitely many $m$.

Among the sets $\suc(b')$ with $b'\in\suc(c)$ choose a minimal one, $\suc(b_0)$, and choose
$b\in\suc(b_0)$. Let $E=\suc(b)$. By transitivity $E\subseteq\suc(b_0)$ and $b\in\suc(c)$, so $E=\suc(b_0)$ by minimality.
Thus $b\in E$. The same argument for any $b'\in E$ gives
\begin{equation}\label{eq:class}
  \suc(b')=E\qquad\text{for all } b'\in E .
\end{equation}

\emph{$W$ is determined by $b$.} Let $k\ge0$. For some $m>k$ we have $\sigma^m(c)\in\lang(W)$. The
letter $b$ occurs in $\sigma^{m-k}(c)$, so $\sigma^k(b)$ is a factor of $\sigma^m(c)$ and lies in
$\lang(W)$. Conversely, let $v\in\lang(W)$. As $W$ is minimal, $v$ occurs in every
sufficiently long word of $\lang(W)$, so it occurs in $\sigma^k(b)$ for all large $k$. So
$\lang(W)$ is the set of all factors of the words $\sigma^k(b)$, $k\ge0$. A subsystem is
determined by its finite factors. Hence $Z$ has at most $|\Sigma|$ minimal subsystems.

\subsection{Linear complexity}
Let $W$, $b$ and $E$ be as above. For $m\ge0$ let
\[
  \ell_m=\min_{e\in E}|\sigma^m(e)|,\qquad L_m=\max_{e\in E}|\sigma^m(e)| .
\]
By \eqref{eq:class}, $\sigma(e)$ contains every letter of $E$, for each $e\in E$. Hence $\ell_{m+1}\ge L_m$ for $m\ge0$. Let
$M=\max_{b'\in\Sigma}|\sigma(b')|$.

Let $n\ge2$ and let $m$ be the least integer with $\ell_m\ge n$. Then $m\ge1$, since $\ell_0=1$. If $m=1$, then
$L_m\le M$. If $m\ge2$, then $L_{m-2}\le\ell_{m-1}<n$. For $e\in E$ the word $\sigma^2(e)$ has at most
$M^2$ letters, each of them bounded or in $E$, so
\[
  L_m\le M^2\max(L_{m-2},C_0)\le M^2(n+C_0).
\]
So in all cases $L_m\le M^2(n+C_0)$.

Let $v\in\lang(W)$ have length $n$. It occurs in $\sigma^k(b)$ for some $k\ge m$, and
$\sigma^k(b)=\sigma^m(t)$ with $t=\sigma^{k-m}(b)$. The growing letters of $t$ lie in $E$. Consider the tiles
$\sigma^m(t_i)$ that an occurrence of $v$ meets. If three of them came from
growing letters, then $v$ would contain a complete tile of length at least $\ell_m\ge n$ and letters on both sides of it, which is
impossible. So the letters $t_i$ of these tiles form a factor $t'$ of $z$ with at most two growing letters. By
Lemma~\ref{lem:gap}, $|t'|\le3G+2$. So there are at most $Q=(|\Sigma|+1)^{3G+2}$ possible words $t'$. The word $v$ is determined by $t'$ and by the place in the first tile where
$v$ begins. There are at most $\max(L_m,C_0)$ such places. Therefore
\[
  p_W(n)\le Q\,M^2\,(n+C_0)\qquad(n\ge2),
\]
since $C_0\le M^2(n+C_0)$. This is a linear bound, and it proves Proposition~\ref{prop:morphic}. \qed

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

If $\kol$ has a parity lock, it is morphic by Proposition~\ref{prop:easy}.

Suppose now that $\kol$ is morphic and has no parity lock. By Lemma~\ref{lem:minimal}(iii) the hull $X$
contains no periodic word. So Proposition~\ref{prop:morphic} applies: $X$ has only finitely many
minimal subsystems, and each has at most linear complexity. By Lemmas~\ref{lem:nonempty} and~\ref{lem:linear},
\begin{equation}\label{eq:finite}
  1\le|R(A)|<\infty\qquad\text{for every minimal subsystem } A\text{ of } X .
\end{equation}

By Lemma~\ref{lem:selfcomp}, $D$ permutes the minimal subsystems of $X$, and there is a minimal
subsystem $A_0$ with $\bark{A_0}=A_0$. Put $A_{i+1}=DA_i$. Then $A_d=A_0$ for some $d\ge1$.
Lemma~\ref{lem:lift} gives a factor $2$ in the first step and no loss in the others:
\[
  |R(A_0)|\ge2\,|R(A_1)|\ge2\,|R(A_2)|\ge\dots\ge2\,|R(A_d)|=2\,|R(A_0)| .
\]
This contradicts \eqref{eq:finite}. So a morphic $\kol$ has a parity lock. \qed

\begin{remark}
A morphic word may have more than linear complexity, so Lemma~\ref{lem:linear} need not apply to the hull $X$ itself.
This is why the proof looks at the minimal subsystems of $X$.
\end{remark}

\section{A lower bound for the length of a lock}\label{sec:bound}

This section is computer-assisted. Theorem~\ref{thm:main} does not depend on it.

\begin{theorem}[computer-assisted]\label{thm:bound}
The words of length $22{,}701{,}073$ that occur in $\kol$ at the positions
\[
  3{,}976{,}161{,}060{,}262\qquad\text{and}\qquad4{,}304{,}951{,}442{,}143
\]
are equal. The first position is even and the second is odd. Hence every parity lock of $\kol$ has length
at least $22{,}701{,}074$.
\end{theorem}

So if $\kol$ is morphic, then all its parity locks are at least this long.

\subsection*{How the pair arises}
Let $a=809{,}110$ and $a'=876{,}020$, and let $P^j$ be the $j$-th iterate of $P$. Two facts are computed.
\begin{enumerate}
\item[(1)] $k_{a+1}=k_{a'+1}=1$.
\item[(2)] $P^j(a)\equiv P^j(a')\pmod2$ for $0\le j\le37$, while $P^{38}(a)=3{,}976{,}170{,}414{,}115$ is odd and
$P^{38}(a')=4{,}304{,}960{,}795{,}996$ is even.
\end{enumerate}
Call the place after the first $n$ letters of $\kol$ the \emph{cut} $n$. Suppose that, for some $j\le37$, the
letters of $\kol$ after the cuts $P^j(a)$ and $P^j(a')$ agree on a length $r_j$, and the letters before these cuts
agree on a length $l_j$. For $j=0$ we may take $r_0=1$ and $l_0=0$. Read these letters as run lengths. The
corresponding runs lie directly after and before the cuts $P^{j+1}(a)$ and $P^{j+1}(a')$. They have equal lengths, and
equal letters because $P^j(a)\equiv P^j(a')\pmod2$. The next run on each side also has the same letter in both places, so at least one more
letter agrees there. There is always another run on the left: the cuts are far from the beginning of $\kol$, since $b-l$ decreases by at
most $1$ from one step to the next, where $b$ is the cut and $l$ the length on the left. Thus we may take for $r_{j+1}$ the sum of the $r_j$ agreeing letters plus $1$, and for $l_{j+1}$ the sum
of the $l_j$ agreeing letters plus $1$. After $38$ steps
this gives
\[
  r_{38}=13{,}347{,}219,\qquad l_{38}=9{,}353{,}854,\qquad r_{38}+l_{38}=22{,}701{,}073 .
\]
The common word begins at the positions $P^{38}(a)-l_{38}+1$ and $P^{38}(a')-l_{38}+1$, which are those of
Theorem~\ref{thm:bound}. They have opposite parity because $P^{38}(a)$ and $P^{38}(a')$ have. The first program below
also finds that the letters just before and just after the common word differ, so the common word
cannot be extended in either direction.

\subsection*{What was run, and how to repeat it}
Two independent programs, which share no code, compute the values in (2) and the common word. Both are in C++.
The first, \path{witness.cpp}, computes the values $P^j(a)$, $P^j(a')$ with tables, compares them with direct
generation of $\kol$ as far as $4\cdot10^8$ terms allow, and compares the two stretches of
$\kol$ letter by letter. The second, \path{check_witness.cpp}, starts from $a$ and $a'$ alone and
uses the scheme above. They are in the folder \path{results/structure/parity-lock-morphicity/lock} of
the repository named in Section~\ref{sec:availability}. The script \path{check-lock.sh} there compiles and runs them, together with
three programs for data that are not used in this paper, and compares the output with the stored output. The script takes 15 to 20 minutes
on one core and about 2.5 GB of memory. It was run again for this paper, and all its checks passed. The second program
alone takes about one minute.

\section{Availability and use of AI}\label{sec:availability}

\emph{Availability.} This paper is a rewritten version of a part of a note that has been public since 18 December
2026 in the repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
in the folder \path{results/structure/parity-lock-morphicity} (first commit \texttt{2c63e56}, 18 December
2026, 01:29 UTC). That version has the equivalence of Theorem~\ref{thm:main} with its proof. Its title stated the equivalence the wrong
way round (``non-morphicity''); the theorem and the proof had it right, and version 4.1 (22 December)
corrected the title. Version 4.2 (22 December), after an outside review, corrected
the definition of ``morphic'', which had been too wide, and the credits for the results used in Section~\ref{sec:morphic}. It also
withdrew a remark that claimed too much about the theorem of Cassaigne and Henry. Theorem~\ref{thm:bound} was
added in version~2 (19 December 2026, commit \texttt{af8b46d}). The note contains further results that are not
part of this paper.

\emph{Use of AI.} The results were discovered with AI research tools, directed by the author. The text of this
paper was written mainly by AI tools.

\emph{Checks.} A separate AI referee checked the present text, found no gap in the proofs, and suggested small
changes, which were applied. The referee read the two programs of Section~\ref{sec:bound} and their stored output, but did not run them. The status paragraph of the note says of the equivalence: ``Proved'' and ``independently refereed
(blind)''; and of Theorem~\ref{thm:bound}, that it is ``a finite computation, checked by two independent sets of
programs that share no code''. The referees were AI systems, not people. The author has read
the abstract and the introduction, and relies on the Lean proof described below and on checks by AI referees for the rest.
No person has checked the proof line by line, and there has been no peer review by a journal.

\emph{Formal proof.} The folder \path{lean} of the same repository has a Lean~4 proof of Theorem~\ref{thm:main}, in both
directions and for $\kol$ with its first letter: the theorem \texttt{morphic\_iff\_lock} in \path{MorThm.lean}. There, morphic
means the coding of a fixed point $\sigma^\omega(a)$ of a nonerasing substitution with $|\sigma(a)|\ge2$. Cobham's theorem, that every morphic word has this
form, is cited and not proved in Lean. For Theorem~\ref{thm:bound} the file \path{KolakoskiCore/ParityLock.lean}
has only the arithmetic (\texttt{thmC\_arith}): the opposite parities of the cuts just before the two places, and the sums and differences of the numbers above. It
also has the fact that a word at both parities excludes all locks up to its length (\texttt{no\_lock\_of\_witness}). It does not prove that the two long words are equal; this rests on the programs. The Lean proofs named here are checked by Lean's kernel and use only
Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). They were also
written with AI tools. A clean rebuild of the whole Lean project has not been done yet: the files were checked in
pieces, with parts of the build reused from earlier runs. Details are in \path{lean/README.md}.

\end{document}